\documentclass[11pt]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,url}
\title{A lower bound of 0.242400007088 for Moser's convex worm problem with reflections}
\author{wearewell124578}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted lower bound for the area of a convex set containing a congruent copy of every planar arc of length one. Reflections are allowed independently for each arc. Testing polygonal arcs of at most 109 segments already forces area strictly above 0.242400007088. The argument extends the placement localization and the area exclusions to the same budget. Fifteen search regions cover both possible relative positions. An affine expansion gives a lower bound of 0.242355607540 for ten segments. The accompanying research notes also solve constrained area problems with elliptic boundary arcs.
\end{abstract}
\section{Scope and inputs}
Write $\alpha_k$ for the least area of a compact convex set containing an isometric copy of every polygonal path of length one with at most $k$ segments, and $\alpha$ for the analogous rectifiable-path problem. Backtracking and self-intersections are allowed. Short polygonal tests can be extended along their last step. Our bounds are
\[
 \boxed{.242400007088<\alpha_{109}\le\alpha
       <.243649429327430486955870 .}
\]
The upper endpoint is inherited from Note 47, Section 25. The new result concerns the lower endpoint. For context, Keller \cite{k} used four polygonal witnesses, Ren and Zheng \cite{rz} obtained $0.24$ with integer certificates, and Choi \cite{c} constructed a universal nonagon. We use the full Euclidean group throughout.

This paper reports the extension in Note 49. The numbered notes in the supplement are mathematical inputs to the proof. In particular, we use the localization of Note 47 (W2--W5) and the section inequalities of Note 48, Sections 1--3. We specify where the change of budget matters.

Let $\mathcal C$ consist of the following necessary conditions from Note 48. Require the five-segment tests, minimum width $W=.438925$ or greater, an inscribed disk of radius $.19735$, and the 87 oriented trapezoid tests of Note 40 (G6 and G7) at every orientation. Each placement may use a separate translation. For a unit normal $u$, let $\ell(y;u)$ be the length of the section at $u\cdot x=y$. Put
\[
 D_\lambda(K;u)=
 \max_{y\in u\cdot K}\big(y-\min(u\cdot K)+\lambda\ell(y;u)\big).
\]
Require $D_{j/10000}(K;u)\ge M_j$ for the height table of Note 40 (G2), for $j=2610,\ldots,3740$ and $3741,3746,\ldots,4636$, with $M_0=W$. Notes 40 and 44 give these conditions for every 109-segment cover.

\section{Localizing the placements}
Fix a unit chord with endpoints numbered 0 and 1 at $(\mp1/2,0)$ respectively. The next three sets of marks, before translation and rotation, are
{\small
\[
\begin{aligned}
 2,3,4\quad&T=\big((-1/4,-\sqrt3/12),(1/4,-\sqrt3/12),(0,\sqrt3/6)\big),\\
 5,\ldots,8\quad&U_0=\big((-u,v),(-w,-v),(w,-v),(u,v)\big),\\
 9,\ldots,12\quad&Z_0=\big((-a,0),(-c,-d),(c,d),(a,0)\big),\\
 2^{44}(u,w,v)&=(3636070985601,2867526324953,2939270410236),\\
 2^{44}(a,c,d)&=(7696581393662,6734508719455,1606570393813).
\end{aligned}
\]
}
Write $(X,Y),(x_U,y_U),(x_Z,y_Z)$ for the centers and $t,\theta,\gamma$ for the angles in radians. Brackets denote twice signed polygon area in the indicated order. For the budget
\[
 Q=2^{48},\quad \eta=.000000007088,\quad B=B_0+\eta.
\]
where $B_0=.242400$, the two branches after normalization are
\[
\begin{aligned}
 &.03<Y<.17,\qquad 0<t<.19,\qquad -.10<y_U-Y<.232,\\
 &-\pi<\theta<-2.97,\qquad -.225<x_Z<.225,\\
 &-.209<y_Z-Y<-.03,\qquad -.105<\gamma<-.03,\\
 &\begin{array}{c|cc}
 &X&x_U\\ \hline
 \text{X<0}&(-.319,-.01)&(-.217,.407)\\
 \text{X>0}&(.01,.319)&(-.020,.122)
 \end{array}
\end{aligned}\tag{1}
\]
We also have $.475<[0,8,5,1,6,4,7]\le 2|K|$. In coordinates with the base from 8 to 5 horizontal and the shorter base above it, write $h_i$ for heights and $-\Delta$ for the lowest height. Then
\[
 h_0<.2291,\quad h_1<.1431,\quad .427<h_4<.443,\quad
 0\le\Delta<.02375.\tag{2}
\]
We give the margin argument because an increase only in the final search would not justify (1).

The diameter estimate of Note 36 and the area of the triangles on the fixed unit chord give
\[
 D<1.022B/.243660<1.01672,\qquad w_{\rm vert}\le 2B=.484800014176 .
\]
As $\sin(\pi/3+.28)/2>2B$, the closest triangle base has $|t|<.28$. Relative to its center the triangle extends at least $.1997$ to each side, more than $.276$ upwards and $.144$ downwards. Note 37 (R2, R4) applies up to $.243660$ and gives the stated range of $Y$ after orientation. The disk of radius $.11$ in the trapezoid and the central chord of length greater than $.76$ in the Z give horizontal half-spans at least $.11$ and $.292$ respectively, using $.38^2-B^2>.292^2$ and $.38\sin(.70999)>B$. Consequently $|X|<.319$, $|x_U|<.407$, $|x_Z|<.225$ and
\[
 -.209<.276-2B<y_Z-Y<2B-.144<.3409 .
\]
The disk also bounds $y_U-Y$ as in (1). This preserves the initial boxes.

In units of $1/Q$, the ordinary, mixed and section rows have errors bounded respectively by the three entries of
\[
 \max(44\cdot216,\ 35\cdot252+64,\ 22\cdot252)<9600 .
\]
The doubled-area rows therefore retain the following margin before nonnegative combination:
\[
 4000000-9600-2Q\eta>210\quad\text{grid units}.\tag{3}
\]
The additional 1000 units for combinations and contractions are untouched. Hypothesis rows for the seven-point polygon and $h_4$ keep their own thresholds. For sector pruning the weighted radius stays within $.013$ as in Note 44 (G3--G5). With $D_0=2^{20}$ the internal polygon $H$, when used, satisfies $H+(2D_0)^{-1}\mathbb B\subseteq K$ for the unit disk $\mathbb B$. Mixed-area symmetry and perimeter at least two give, with $S_H,S_K$ the boundary length measures,
{\small
\[
 \int(h_K-h_H)\,dS_H
 =2(|K|-|H|)-\int(h_K-h_H)\,dS_K
 \le 2(B_0-|H|)+2\eta-1/D_0 .
\]
}
Otherwise the whole angular interval is retained. These are implications at each node, so margins do not accumulate along a branch.

Apply W3 and W4 of Note 47 first to eliminate the alternative handedness, angular intervals, central $X$ and outlying coordinates, then the bad height and polygon-area cases. Before using the last four trees, let $s$ be the chord midpoint height, $d_0=s+\Delta$ and $\beta=\pi+\theta$. The seven-point area is
\[
 S=v\cos\beta+(u-w)s+w h_4>.2375 .
\]
Note 41 (G21) now gives
\[
 \Delta\le(B-S)/u<.02375,\qquad
 d_0\le\frac{B-v(1-.172^2/2)-wW}{u-w}<.1431.
\]
Thus $h_1\le d_0$ and $h_0\le d_0+.172/2$. All 19 height constants still exceed $2v+.02375$. This permits the last four localization trees. The margin in (3) also applies to the two negative roots originally run at $.242400$ in Note 48. No root run only at $.242350$ is promoted by this argument.

\section{Excluding both branches}
Split only $x_U$ at the root level. The nominal doubled-area cutoff is $\lceil Q\,242400/500000\rceil$ with the margin in (3). The other eight variables retain their full branch ranges. The table gives the complete root cover.
\begin{center}\small
\begin{tabular}{cccrr}\toprule
Root&Sign of $X$&Range of $x_U$&Nodes&Closed leaves\\\midrule
e0 & - & $[-.217,-.193]$ & 4,573,145 & 1,869,324\\
e1 & - & $[-.193,-.181]$ & 4,050,330 & 1,907,521\\
a1 & - & $[-.181,-.143]$ & 11,375,703 & 5,547,398\\
b1 & - & $[-.143,-.120]$ & 10,095,564 & 5,392,831\\
c1 & - & $[-.120,-.102]$ & 7,512,458 & 4,207,641\\
c2 & - & $[-.102,-.08]$ & 8,347,782 & 4,927,616\\
a2 & - & $[-.08,.407]$ & 14,752,664 & 8,968,021\\
a3 & + & $[-.020,.001]$ & 5,826,468 & 3,058,988\\
b3 & + & $[.001,.021]$ & 7,106,721 & 3,822,433\\
b4 & + & $[.021,.037]$ & 9,853,198 & 5,178,690\\
d1 & + & $[.037,.055]$ & 12,619,866 & 6,094,923\\
d2 & + & $[.055,.069]$ & 10,263,032 & 4,958,503\\
d3 & + & $[.069,.084]$ & 15,130,193 & 6,495,494\\
b2 & + & $[.084,.098]$ & 15,051,147 & 6,238,116\\
a4 & + & $[.098,.122]$ & 9,534,494 & 3,737,260\\
\bottomrule\end{tabular}
\end{center}
For each box, bound the excess over budget from below by affine rows obtained from actual marked cycles, directional mixed area or integration of sections. The angle variables use intervals for sine and the cosine deficit. In the section step write $y_0=2v$ and let $f(r)$ be the piecewise linear lower bound from the height table on the highest position of a section of length at least $r$. Insert actual marks on either side of the short base in the admissible alternating height order of Note 48, Theorem 1. If $S$ is the resulting signed doubled area, $A$ a high mark and $m$ a certified width at $y_0$, a contribution to the doubled-area bound for $0\le p\le q\le m$ is
{\small
\[
 S+p f(p)+2\int_p^q f(r)\,dr+(m-q)f(q)-(m+q)y_0
      +\frac{p}{2u}[8,5,A].
\]
}
The order, joining heights and rounded constants must hold throughout the box. A hypothetical top mark used to guide floating-point search is excluded from the integer proof.

Close a box only on a strictly positive integer-checked combination, or when all windows of a required new test are excluded. A one-sided contradiction removes only the certified side. Otherwise a new test retains the previous marks and branches over all possible windows, including both hands when necessary, or a coordinate is bisected. Hitting a resource limit does not certify a box. In particular root a4 covers the previously unresolved positive interval without fixing any extra marks.

The 15 roots account for 146,092,765 nodes and 72,404,759 closed leaves. The proof uses the integer inequalities and exhaustive branching, not the counts. Any actual placement in a body satisfying $\mathcal C$ would survive along at least one child at each step. The closed root cover contradicts this, proving
\[
 \boxed{|K|>.242400007088 .}
\]
No prescribed inner polygon or exterior frame enters the exclusion. To pass to the infimum, the equilateral test gives width at least $\sqrt3/4$. The triangles on a diameter then bound the diameter uniformly along a minimizing sequence. Translate and take a Hausdorff limit. For each test separately take a convergent subsequence of placements. Area is continuous and the limit covers every test, proving the strict inequality for the minimum.

\section{Fewer segments}
For the transfer of Note 48, Sections 4--6, the angle $\phi$ between the diameter and the closest triangle base satisfies
\[
 \tfrac12\sin(\pi/3+\phi)\le 2|K|/D\le .484800014176
 <\tfrac12\sin(\pi/3+.28).
\]
The original slope bound $.288$ persists. With that base horizontal, join the extreme left and right supports by $y=mx+c$ and expand by
\[
 (x,y)\mapsto(x,y+e(y-mx-c)).
\]
Each vertical section contains a fixed point. The image contains $K$ and has area $(1+e)|K|$. For linear part $A$, $b=\|A^{\mathsf T}u\|$ and $\nu=A^{\mathsf T}u/b$, its height functional is $bD_{\lambda(1+e)/b^2}(K;\nu)$. The short-test checks in the supplement give $\mathcal C$ for the expanded body under the contrary budget $B/(1+e)$, with $10^9e=183200,20$ for $k=10,107$ respectively. Hence
\[
 \alpha_{10}>.242355607540,\qquad \alpha_{107}>.242400002239.
\]
\section{Scope of the supplementary results}
The six-point and nine-point conditions in Note 49, Sections 5--18, are separate restrictions. In particular Theorem 12 describes unique minimizers with chains of elliptic arcs and tangent segments in three constrained problems. These do not classify the unrestricted minimizer.

\paragraph{Reproduction.} See the supplement guide for the source notes and commands. The large trees are regenerated from programs and root parameters. The initial runs checked nodes during search. A second independent end-to-end replay has not been performed. This is a research preprint with substantial AI assistance.

\end{document}